\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\norm}[1]{\lVert#1\rVert_2}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Krylov}{\mathcal K}
\title{A sharp fixed-iteration sensitivity bound for\\first-column selection in Twin CG}
\author{Zackary Loevseth\\\small Independent research}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Twin conjugate gradients use the CG coefficients from one right-hand
side to update all systems. We examine a retrospective first-column
selection criterion based on the smaller ordinary CG Euclidean residual
after a fixed positive number of steps. In exact arithmetic on
\(\diag(1,2,4,8,16,32)\), with equal-norm right-hand sides in
\(\{1,2,4\}^6\) and three steps, the uniquely maximizing unordered pair
makes the larger of the two relative residuals over \(3.362476453212\)
times as large when using the individually better column first. An
exact census of 17,376 equal-norm pairs gives 337 strict factor-two
examples. The previously known component-ratio estimate implies a
strict factor-four upper bound in the positive diagonal setting.
We prove this bound is sharp as a supremum for every fixed positive
step count, allowing the dimension and spectrum to vary: an explicit
two-node example and appended large eigenvalues give strictly ordered
ordinary residuals and ratios tending to four. These results concern
fixed iterates in exact arithmetic, not tolerance-based stopping,
running time, floating-point stability, or a selection rule prescribed
in the Twin CG paper.
\end{abstract}

\section{Introduction}
The conjugate gradient (CG) method for a symmetric positive definite
linear system has a residual polynomial determined by the right-hand
side and initial iterate. In Twin CG, as introduced by Herre, Morgan,
Saparamadu and Williams~\cite{twin}, the first column supplies the CG
scalars for every right-hand side. The common polynomial allows many
inner products to be avoided. The original article also explains how
different spectral weights affect the residual when a polynomial is
transferred to another column, and studies stability controls and
practical stopping criteria.

We isolate a narrower mathematical question: take exactly \(m\)
iterations, starting with zero initial guesses, and compare
two possible coefficient-generating columns. If the ordinary CG
relative residual of one column at iterate \(m\) is strictly smaller,
must using it first control the worst relative residual over both
systems? The rule is retrospective: determining the ordering
requires both ordinary residuals. We do not attribute it to the
authors of~\cite{twin}. Nor do we equate this comparison with the
separate seeded projection phase in their Section~7, their
correction and reordering procedures, or their floating-point
stability study.

We first certify a finite six-dimensional example with a ratio
exceeding three, including an exhaustive exact comparison
on the specified finite alphabet. We then show that the
component-ratio upper estimate in~\cite[Theorem 2.1]{twin}
is sharp for this comparison in a variable-spectrum family,
for each prescribed positive step count. The bound itself follows
from the established polynomial transfer property, and is not
claimed as a new transfer theorem. A related estimate for GMRES
polynomial transfer appears in~\cite[Theorem 5]{embree}.

\section{Fixed-step Twin CG and the residual polynomial}
\label{sec:setup}

Let \(A=\diag(\lambda_1,\ldots,\lambda_n)\) with each
\(\lambda_i>0\), and let \(b,c\) be two nonzero columns with
entries in \(\{1,2,4\}\) and equal Euclidean norms.
Use zero initial guesses. In each run \(s\) denotes the
first, coefficient-generating column, and \(t\) denotes
either target. For a prescribed positive integer \(m\)
assume both runs are defined through \(m\) steps, with
no convergence-based early stopping. Set
\[
 E(s,t)=\frac{\norm{r_m(t\mid s)}^2}{\norm{t}^2},
 \qquad
 W(s)=\max_{t\in\{b,c\}}E(s,t).
\]
Orient a pair with strictly ordered own-column residuals by
\(E(b,b)<E(c,c)\). Its worst-column \emph{unsquared} relative
residual ratio is
\begin{equation}\label{eq:ratio}
 \mathcal R=\sqrt{\frac{W(b)}{W(c)}} .
\end{equation}
The denominator is strictly positive by the strict ordering.
A strict factor-two worsening means \(W(b)>4W(c)\).
The own-column values are the usual ordinary CG residuals,
normalized by the column norm.

In Algorithm 2.1 of~\cite{twin} the common coefficients
from the first column \(s\) generate the update
\[
 \alpha_j=\frac{r_j(s)^\top r_j(s)}{d_j(s)^\top A d_j(s)},
 \qquad
 X_{j+1}=X_j+\alpha_j D_j,\qquad
 R_{j+1}=R_j-\alpha_j A D_j ,
\]
\[
 \beta_j=\frac{r_{j+1}(s)^\top r_{j+1}(s)}
                 {r_j(s)^\top r_j(s)},\qquad
 D_{j+1}=R_{j+1}+\beta_j D_j .
\]
Here \(R_j=B-AX_j\) is the residual matrix, \(D_j\)
the matrix of search directions, \(d_j(s)\) its seed
column, and \(B\) the two-column right-hand-side matrix
with \(s\) first. The matrices begin at \(X_0=0\),
\(R_0=D_0=B\). The paper checks convergence during
these updates; we instead inspect the prescribed iterate.

\begin{lemma}\label{lem:polynomial}
There is a residual polynomial \(p_j^{(s)}\) of degree at
most \(j\), with \(p_j^{(s)}(0)=1\), for which
\[
 r_j(t\mid s)=p_j^{(s)}(A)t.
\]
With more than \(j\) distinct eigenvalues carrying positive
seed mass, it is uniquely characterized by
\begin{equation}\label{eq:ortho}
 \sum_{i}w_i x_i^\ell p_j^{(s)}(x_i)=0\quad
 (0\le\ell<j),\qquad p_j^{(s)}(0)=1 ,
\end{equation}
where \(x_i\) are the distinct diagonal values and
\(w_i=\sum_{\nu:\lambda_\nu=x_i}s_\nu^2>0\).
\end{lemma}
\begin{proof}
The shared scalar recurrence gives the same residual
polynomial for each target by induction. Subtraction of a
multiple of \(A D_j\) preserves the constant coefficient
one and increases the degree by at most one.
The seed column follows ordinary CG, where the residual
after \(j\) steps is orthogonal to
\(\Krylov_j(A,s)=\operatorname{span}(s,As,\ldots,A^{j-1}s)\).

For completeness, index search directions from zero and
start with \(d_0=r_0=s\). Suppose directions through
\(d_i\) span \(\Krylov_{i+1}\), are pairwise \(A\)-orthogonal,
and \(r_i\perp\Krylov_i\). Since
\(r_i^\top d_i=\norm{r_i}^2\), the step length eliminates
the \(d_i\) component and preserves the earlier
orthogonalities. Using \(Ad_k=(r_k-r_{k+1})/\alpha_k\)
shows \(r_{i+1}^\top Ad_k=0\) for \(k<i\) and
\(r_{i+1}^\top Ad_i=-\norm{r_{i+1}}^2/\alpha_i\).
The displayed \(\beta_i\) therefore makes \(d_{i+1}\)
conjugate to every previous direction. A nonzero
residual gives the next independent direction.
No polynomial of degree at most \(j\) with constant term
one vanishes at more than \(j\) distinct positive
nodes, so the nonzero-residual condition needed through
step \(j\) is satisfied here. Orthogonality in spectral
coordinates gives \eqref{eq:ortho}. If two candidates
differ by \(zq(z)\), \(\deg q<j\), testing their
difference against \(q\) gives
\(\sum_i w_i x_i q(x_i)^2=0\), which forces \(q=0\).
\end{proof}

For exact finite computation the moment equations
\eqref{eq:ortho} have integer coefficients when the
nodes and seed are integers. Write
\(\mu_\ell=\sum_i w_i x_i^\ell\).
The \(j\) rows are
\((\mu_\ell,\ldots,\mu_{\ell+j})\), \(0\le\ell<j\).
The matrix after deletion of the first column is
positive definite, since its quadratic form on the
coefficients of a polynomial \(q\), \(\deg q<j\), is
\(\sum_i w_i x_i q(x_i)^2\).
Alternating deleted-column minors give an integer null
vector, normalized by its constant coefficient.

An independent exact computation can instead use the
subset-polynomial identity
\begin{equation}\label{eq:subset}
 F_j(z)=\sum_{|S|=j}
 \left(\prod_{i<k\in S}(x_k-x_i)^2\right)
 \prod_{i\in S}w_i(x_i-z),\qquad
 p_j^{(s)}(z)=\frac{F_j(z)}{F_j(0)}.
\end{equation}
The denominator is positive. To check \eqref{eq:ortho},
group terms of \(\sum_i w_i x_i^\ell F_j(x_i)\)
according to \(T=S\cup\{i\}\).
Terms with \(i\in S\) vanish; each remaining group, with
\(|T|=j+1\), equals
\[
 (-1)^j\left(\prod_{i<k\in T}(x_k-x_i)^2\right)
 \left(\prod_{k\in T}w_k\right)
 \sum_{i\in T}\frac{x_i^\ell}
                   {\prod_{k\in T,\ k\ne i}(x_i-x_k)} .
\]
The final sum is the leading degree-\(j\) coefficient
of the Lagrange interpolant of \(z^\ell\) on \(T\),
and is zero for \(\ell<j\). Thus uniqueness supplies the
identity. This is an exact way to generate the polynomials
without iterating the vector recurrence or solving the
moment system; no originality is claimed for the identity.

\section{A finite six-dimensional extremum}
\begin{theorem}[Exact finite census]\label{thm:finite}
Let \(A=\diag(1,2,4,8,16,32)\), \(m=3\),
and restrict to distinct,
equal-norm columns \(b,c\in\{1,2,4\}^6\).
Among the 17,376 unordered pairs, orient them by
\(E(b,b)<E(c,c)\) (the ordinary CG relative residual squares are unequal
in every distinct equal-norm pair in this finite domain).
The unique maximizing unordered pair is
\[
 b=(4,4,2,4,1,4)^\top,\qquad
 c=(4,1,4,4,4,2)^\top.
\]
Its ratio lies in
\[
 3.362476453212<\mathcal R<3.362476453213 .
\]
Exactly 337 unordered pairs have \(\mathcal R>2\),
and none have \(\mathcal R=2\).
\end{theorem}

Here all coordinates are nonzero and the six diagonal
entries are distinct and positive, so both runs are
well defined for all three steps. We give an exact
certificate for the maximizing pair and describe the
exhaustive computations establishing the maximum.

Both squared norms are 69. The final residual polynomials are
\begin{align*}
 p_3^{(b)}(z)&=
 \frac{662181696-495486943z+60850650z^2-1438739z^3}{662181696},\\
 p_3^{(c)}(z)&=
 \frac{7195244064-3692782058z+332788071z^2-7101277z^3}{7195244064}.
\end{align*}
Their evaluated numerator vectors, in increasing diagonal
order, are
\begin{align*}
 v_b&=(226106664,-96899502,-438234972,-143906616,\\
 &\hspace{2.8cm}2419082064,-26934432),\\
 v_c&=(3828148800,1084022016,-2705756760,-4684429680,\\
 &\hspace{2.8cm}4217646720,-2893441824).
\end{align*}
For each seed \(s\), direct substitution gives
\(\sum_i s_i^2\lambda_i^\ell v_{s,i}=0\)
for \(\ell=0,1,2\). With its listed denominator \(d_s\),
the residual on \(t\) has coordinates \(t_i v_{s,i}/d_s\)
and its squared relative norm is
\(\sum_i t_i^2 v_{s,i}^2/(69d_s^2)\). The exact fractions are
\begin{center}
\small
\begin{tabular}{lll}
\toprule
&Target \(b\)&Target \(c\)\\
\midrule
Seed \(b\)&
\(\displaystyle\frac{6884835617259131}{26263400432033952}\)&
\(\displaystyle\frac{2718493098303956617}{840428813825086464}\)\\[10pt]
Seed \(c\)&
\(\displaystyle\frac{340887346415578753}{1550449679989747956}\)&
\(\displaystyle\frac{110893599897977785}{387612419997436989}\)\\
\bottomrule
\end{tabular}
\end{center}
Integer comparison gives
\[
 E(b,b)<0.513^2<0.534^2<E(c,c)<0.535^2,\qquad E(c,b)<E(c,c),
\]
and \(E(b,c)>1.798^2>4E(c,c)\).
Thus \(W(b)=E(b,c)\) and \(W(c)=E(c,c)\), with
\[
 \mathcal R^2=
 \frac{311659771836713100318250818647473}
      {27565269631189352016555000407040}.
\]
The stated decimal bounds are certified by comparing
this rational with the squares of the endpoints.
The following relative residual histories are truncated
downward to ten decimals, not rounded to nearest.
\begin{center}
\small
\begin{tabular}{crrrr}
\toprule
&\multicolumn{2}{c}{\(b\) first}&\multicolumn{2}{c}{\(c\) first}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Step&on \(b\)&on \(c\)&on \(b\)&on \(c\)\\
\midrule
0&1&1&1&1\\
1&1.1705886458&0.7832003433&1.4346635010&0.9253319184\\
2&0.7132460008&1.1454625654&1.1323013762&0.7891559936\\
3&0.5120015904&1.7985132866&0.4688960805&0.5348775855\\
\bottomrule
\end{tabular}
\end{center}
The coordinate at eigenvalue 16 has seed component 1 in
\(b\) and target component 4 in \(c\). It carries the
fraction \(53078984420557824/55479450985795033\) of the
squared residual energy on \(c\) when \(b\) is first,
between \(95.67\%\) and \(95.68\%\).

\paragraph{Census.}
The finite domain has 729 vectors. Group them by
exact squared norm, not by multiset of components:
different multisets may have the same norm.
The coefficients \(n_g\) of \((z+z^4+z^{16})^6\)
give 25 nonempty norm groups and certify that
\(\sum_g\binom{n_g}{2}=17,376\).
For every unordered pair inside a group, orient it
by comparing the exact own-column residual squares.
Compute the off-diagonal entries \(E(b,c),E(c,b)\)
by the same polynomial-evaluation rule and compare
\(W(b)/W(c)\) as a reduced fraction, without floating-point
arithmetic. The moment-polynomial calculation writes
all 729 cubics, 17,376 pair records and 25 group summaries.
A direct rational vector recurrence in a second
implementation runs both coefficient-source orderings,
checks residual vectors against \(B-AX\), checks ordinary
CG orthogonality and compares all cubic values and pair
records. A third independent implementation enumerates
disjoint position masks for components 2 and 4, constructs
polynomials by \eqref{eq:subset}, scans all distinct unordered
pairs and filters by exact norm. It reproduces all records
and the group summaries, including the histories of both
winning orderings. The counts are
\begin{center}
\begin{tabular}{lr}
\toprule
Quantity&Count\\
\midrule
All distinct unordered pairs&265,356\\
Equal-norm pairs&17,376\\
Own-column ordering ties&0\\
\(\mathcal R<2\)&17,039\\
\(\mathcal R=2\)&0\\
\(\mathcal R>2\)&337\\
Maximum multiplicity&1\\
\bottomrule
\end{tabular}
\end{center}
The independent calculation gives the following strict
bounds on the runner-up:
\[
 3.295728226405<\mathcal R_{\rm second}<3.295728226406.
\]
The finite maximum and its uniqueness in Theorem~\ref{thm:finite}
are computational statements, certified by these complete
exact enumerations. The concrete witness can be checked
directly without any census.

\section{Sharp universal supremum for fixed iteration count}
\begin{theorem}\label{thm:sharp}
Fix any integer \(m\ge1\). Consider finite positive diagonal
matrices of arbitrary dimension and pairs of equal-norm
columns from \(\{1,2,4\}\) with defined \(m\)-step runs
and strictly ordered ordinary residual squares
\(E(b,b)<E(c,c)\). Then the supremum of
\(\mathcal R\) in \eqref{eq:ratio} is four, and every
admissible pair satisfies \(\mathcal R<4\).
The lower construction uses only entries 1 and 4.
\end{theorem}
\begin{proof}
\textbf{Upper bound.}
For the same polynomial, the residual coordinate on
\(c\) changes from its counterpart on \(b\) by a
component ratio \(c_i/b_i\le4\).
Equal norms give
\(E(b,c)\le16E(b,b)\).
This is the component-ratio estimate from
\cite[Theorem 2.1]{twin} in the present diagonal setting.
Consequently
\[
 W(b)\le16E(b,b)<16E(c,c)\le16W(c),
\]
and \(\mathcal R<4\). It remains to construct
ratios arbitrarily close to four while preserving strict
ordering.

\medskip
\noindent\textbf{One step at two distinct eigenvalues.}
Let \(N>32\) be an integer and put
\(\delta=(N-16)/4,\ L=1+\delta\).
Use \(N-16\) coordinates with eigenvalue 1 and one
coordinate with eigenvalue \(L\). Column \(b\) has a single
entry 4 at a unit eigenvalue, and ones elsewhere. In
\(c\), move this 4 to the \(L\) coordinate, replacing its
previous position by 1. Each column has squared norm \(N\).
The seed's squared mass at \(L\) is \(H=1\) for \(b\)
and \(H=16\) for \(c\); the mass at the unit node is \(N-H\).
The one-step residual polynomial is
\[
 p_H(z)=1-\frac{Nz}{N+H\delta},
 \qquad
 p_H(1)=\frac{H\delta}{N+H\delta},\qquad
 p_H(L)=-\frac{(N-H)\delta}{N+H\delta}.
\]
The unnormalized squared own-column residual is
\[
 U_H=\frac{NH(N-H)\delta^2}{(N+H\delta)^2}.
\]
Clearing positive factors, the sign of \(U_{16}-U_1\)
is the sign of
\[
 (N-16)(5N-16)^2-(N-1)(5N-64)^2
 =15N(7N-128)>0.
\]
The required strict own-column ordering therefore holds.
For either seed the magnitude at \(L\) exceeds that at 1
since \(N-H>H\) for \(N>32\).
Moving 15 units of squared mass from the unit node
to \(L\) makes \(c\) the strictly worse target
under either polynomial. Thus the squared ratio is
\[
 \mathcal R_1^2=
 \frac{(N-16)+16(N-1)^2}{16N(N-16)}
 \left(\frac{N+16\delta}{N+\delta}\right)^2
 =\frac{(16N-31)(5N-64)^2}{(N-16)(5N-16)^2}
 \longrightarrow16
\]
as \(N\to\infty\). This proves the one-step case.

\medskip
\noindent\textbf{Appending large eigenvalues for fixed \(m\ge2\).}
Append \(m-1\) coordinates with eigenvalues
\(M,2M,\ldots,(m-1)M\), for \(M>L\), and entry 1
in both columns. Their equal squared norms are now
\(N+m-1\). There are \(m+1\) distinct nodes with
positive masses, so \(m\) steps are well defined
by Lemma~\ref{lem:polynomial}.
For fixed \(N\) and \(m\) we show that as \(M\to\infty\),
the step-\(m\) polynomial approaches the corresponding
one-step polynomial on the original two nodes and
its values at the appended nodes tend to zero.

Write the distinct nodes as \(x_i\), with total seed
weight \(w_i\), and put \(d_i=\prod_{j\ne i}(x_i-x_j)\).
For any \(\ell<m\) the leading degree-\(m\) coefficient
of the Lagrange interpolant of \(z^\ell\) on the
\(m+1\) nodes is zero; hence
\(\sum_i x_i^\ell/d_i=0\).
The Vandermonde rows \((x_i^\ell)_i,\ 0\le\ell<m\),
have rank \(m\). By \eqref{eq:ortho}, the vector
\((w_i p_m(x_i))_i\) is proportional to \((1/d_i)_i\).
No value is zero, since then all would vanish,
contradicting \(p_m(0)=1\), since a polynomial of
degree at most \(m\) cannot vanish at all \(m+1\) distinct nodes.
For the original nodes, denoting their denominators
by \(d_{(1)},d_{(L)}\), this gives
\[
 \frac{p_m(L)}{p_m(1)}
 =\frac{N-H}{H}\frac{d_{(1)}}{d_{(L)}}
 \longrightarrow-\frac{N-H}{H}.
\]
Indeed \(d_{(1)}/d_{(L)}\to-1\) since the factors
involving the large nodes have ratio tending to 1.
Each appended-node denominator has order \(M^m\),
whereas \(d_{(1)}\) has order \(M^{m-1}\).
The appended weights equal 1, so
\(p_m(jM)/p_m(1)=O(M^{-1})\) for \(1\le j\le m-1\),
at fixed \(N,m\).

Let \(\ell_i(z)\) denote the Lagrange basis polynomials.
At zero the coefficients for nodes 1 and \(L\) tend
to \(L/(L-1)\) and \(-1/(L-1)\) respectively.
For any large node its coefficient at zero is
\(O(M^{-2})\): the numerator contains two fixed
factors and \(m-2\) growing factors, whereas the
denominator has \(m\) growing factors. Divide the
interpolation identity at zero by \(p_m(1)\).
Then
\[
 \frac{1}{p_m(1)}
 \longrightarrow \frac{L}{\delta}
                  +\frac{N-H}{H\delta}
 =\frac{N+H\delta}{H\delta}.
\]
The limiting value is positive, yielding the asserted
limit of \(p_m(1)\), that of \(p_m(L)\) by the ratio,
and vanishing of \(p_m(jM)\) at every appended node.
The latter coordinates contribute vanishing residual
energy. The new relative scores have the common
normalization \(N+m-1\), which cancels when comparing
the ordering and ratios. For fixed \(N\), the strict
own-column ordering and the strict worst-target
choices persist at sufficiently large finite \(M\) by
convergence. First choose a finite \(N\) with
\(\mathcal R_1\) as close as desired to four; then choose
a sufficiently large finite \(M\) for that \(N\).
No interchange of limits is necessary. This proves
the supremum at the prescribed step count.
\end{proof}

The original finite domain in Theorem~\ref{thm:finite}
has a smaller maximum; Theorem~\ref{thm:sharp}
varies dimension and spectrum and does not improve
that finite maximum. For illustration only,
in the exact family with \(m=3,\ N=10^6,\ M=10^{18}\)
the archived rational checks give
\(3.999989724956<\mathcal R<3.999989724957\).
Grouped CG and independent Lagrange evaluation agreed;
the independent subset-polynomial check additionally
reproduced the family brackets. The unbounded proof,
not this highly scaled numerical example, establishes
the sharp supremum.

\section{Scope and reproducibility}
All comparisons use exact arithmetic and zero starting
guesses. The ratio measures the worst of the two
Euclidean relative residuals at an exact fixed iteration,
not a convergence rate or time-to-tolerance. Euclidean
CG residuals need not decrease monotonically. The
finite experiment has full support in every column;
the family uses repeated unit nodes and widely separated
diagonal values. Its limiting construction changes
dimension and conditioning, so it does not assert
sharpness under fixed condition-number, dimension or
spectral constraints. Strict order prevents attainment
of four. The result does not study floating-point
roundoff, stopping rules, preconditioning, Global CG,
the additional seed-deflation variant or multiple
restart phases of~\cite{twin}. In particular it does
not refute the paper's practical solver, nor establish
benefits or defects in an actual implementation.

The original offline evidence includes the moment,
rational vector-update, verification and family codes,
and exact tabulated results. The independent reviewer
recomputed all 729 polynomials, 17,376 pair records,
25 group summaries, both complete winning histories
and 20 family brackets by a distinct method, and
checked 18 further finite cases. The review replay
matched all eight generated output files byte for byte.
The primary versioned Twin CG PDF was checked against
the archived copy. The original computations and analytic argument were not
proof-assistant verified. A subsequent Lean companion verifies the
strict upper estimate for arbitrary common polynomial evaluations,
the grouped one-step family and its sharp supremum, and the
explicit six-node witness arithmetic. It does not formalize the CG
recurrence, the large-node limit for general \(m\), or the finite census.
The finite domain is certified computationally; the
general sharp supremum is an analytic result, not
extrapolation from those checks. The literature
screen included the Twin CG paper and adjacent
polynomial transfer work; it cannot establish priority.

\paragraph{Reproducibility.}
The supplementary files include the exact fixed-step census input, polynomial, pair, group and history tables, direct recurrence output, and extension-family checks. Run \texttt{python3 -I independent.py .} from the extracted \texttt{anc/} directory with assertions enabled. The independent checker recomputes the exact census and compares the archived tables. Only the file inventory and text-file extensions were adapted to this selected public-appropriate subset; the mathematical computations and comparisons are unchanged.

\paragraph{AI assistance.}
I designed the AI orchestration, including the research instructions and verification workflow. OpenAI GPT models contributed to the mathematical arguments, computational checks, manuscript preparation and Lean formalization. Separate AI-assisted reviewers checked the arguments and evidence.

\section*{Public Lean source and mechanical verification}
The companion contains 23 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q573-twin-cg-sensitivity-lean/tree/84a9bd3bf78f5340c4eab305b178a0a248dbc4ac}{Lean source} and \href{https://github.com/ZackaryLoevseth/q573-twin-cg-sensitivity-lean/actions/runs/52159101357}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.

\end{document}